\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,tabularx}
\usepackage{microtype}
\usepackage[hidelinks,pdfencoding=auto]{hyperref}
\hypersetup{
  bookmarksnumbered=true,
  bookmarksdepth=2,
  pdfauthor={Qian Peng and Peiwei Wu},
  pdftitle={Parallel rigidity, conference key agreement and net randomness expansion in arbitrary Type-III commuting von Neumann algebras},
  pdfsubject={Even-input GHZ, the Mermin-Peres magic square, binary linear systems, recoverable games and counterexamples for arbitrary finite games}
}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newcommand{\E}{\mathbb{E}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cH}{\mathcal{H}}
\newcommand{\cM}{\mathcal{M}}
\newcommand{\cK}{\mathcal{K}}
\newcommand{\id}{\mathbf{1}}
\newcommand{\dcl}{\delta_{\mathrm{cl}}}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\GHZ}{\mathrm{GHZ}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\dist}{\operatorname{dist}}
\title{\Large\bfseries
  Parallel rigidity, conference key agreement\\
  and net randomness expansion\\
  in arbitrary Type-III commuting von Neumann algebras\\[.6em]
  {\large\mdseries
  Even-input GHZ for \(r\ge 3\), the Mermin--Peres magic square,\\
  classically inconsistent binary linear systems (BCS) and\\
  recoverable finite games with strict classical gaps}\\[.5em]
  {\normalsize\mdseries\itshape
  Explicit counterexamples to a universal theorem for arbitrary finite games}}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{January 1, 2027}

\begin{document}
\maketitle
\begin{center}\small Preprint \(\cdot\) v1.0.1\end{center}

\begin{abstract}
We study parallel rigidity, conference key agreement and net randomness
expansion when each device receives a whole question word and returns one
answer word. Soundness holds for normal states on pairwise commuting von
Neumann algebras of arbitrary type, including arbitrary Type-III algebras.
For even-input GHZ with \(r\ge3\), the parallel promise certifies the states
and private parity distributions. Independent inputs with odd columns
ignored also identify the Pauli measurements. The Mermin--Peres magic
square certifies two Bell pairs per cell. For classically inconsistent
binary linear systems (BCS) with perfect commuting play, traces on the
solution algebra classify the tested moments.

For security we use independent local question lists. We prove net
expansion for recoverable finite games with strict classical gaps and
perfect commuting strategies, including the BCS above.
Every such two-port game gives a key and hence
supports a conference over isolated links. GHZ gives a conference key
directly among the \(r\) ports. Per submitted cell the achievable GHZ key
rates approach \(1/[2(r-1)]\) and the net expansion rates approach
\((r-1)/2\). Both rates approach one for the square. Key converses hold for
the specified honest sources. Rigidity is stable at fixed size. At
fixed positive rate slack, security allows a positive fraction of faulty
blocks as the number of blocks grows. Explicit
counterexamples to a universal theorem for arbitrary finite games exhibit
deterministic perfect play, an independent participant despite a strict
gap, and nonunique perfect representations of a connected inconsistent BCS.
\end{abstract}

\clearpage
\section{Results and scope}\label{sec:scope}

In a parallel experiment, every answer at a port may depend on its
entire input. A division into cells is a feature of the test. One must
prove any independence of the measured records. Our starting point is a
property of valid tuples of records. Given the questions, the remaining
records determine any one missing record. This gives both a way to copy
an observable in perfect play and a bound on the total probability
charged to a family of partial observations in noisy play.

\begin{theorem}[Scope of the parallel results]\label{thm:scope}
Fix the game and number of ports. Suppose the game admits a perfect
commuting strategy. Use the record maps and the independent local
question laws of Section~\ref{sec:games}. Let \(\dcl>0\) denote the minimum
classical loss and \(\nu_0>0\) the smallest probability in a public choice
of port made independently of the devices. The following rates are
achievable from below in bits per submitted cell, counting ignored cells.
\begin{center}
\normalfont\small
\renewcommand{\arraystretch}{1.22}
\begin{tabularx}{\linewidth}{@{}Xll@{}}
\toprule
Test & Key & Net expansion\\
\midrule
Even-input GHZ, \(r\ge3\) & \(1/[2(r-1)]\) & \((r-1)/2\)\\
Mermin--Peres magic square & \(1\) & \(1\)\\
Classically inconsistent BCS & \(\dcl/2\) & \(\dcl/2\)\\
Two-port recoverable game & \(\dcl/2\) & \(\dcl/2\)\\
General recoverable game & No general conference claim & \(\nu_0\dcl/2\)\\
\bottomrule
\end{tabularx}
\end{center}
The GHZ key is common to all \(r\) users. A two-port key can be used on
each edge of a star with a separate isolated port at the center for
each edge. The key and expansion protocols are separate experiments.
For fixed positive rate slack, the key error decays exponentially and the
expansion error vanishes after charging all random bits. Both protocols
allow a positive fraction of faulty blocks at fixed block size.
\end{theorem}

Section~\ref{sec:rigidity} proves the rigidity statements at perfect
score and their stability for each fixed parallel size. In general it
establishes commutation between the tested cell algebras within each
port. Uniqueness of the trace on a BCS solution algebra characterizes
uniqueness of all tested polynomial moments. The original incidence law
and the original GHZ promise require separate arguments.
Sections~\ref{sec:perfect}--\ref{sec:hash} turn a perfect-block entropy
bound into a uniform estimate for arbitrary noisy word measurements.
Sections~\ref{sec:conference}--\ref{sec:rates} prove
Theorem~\ref{thm:scope}, and Section~\ref{sec:converse} gives converse
bounds for specific honest sources. Appendix~\ref{sec:limits} gives the
counterexamples. In particular, a strict gap alone need not distribute
secrecy across each cut.

\subsection*{Model and error criterion}
Let \(\cM_1,\ldots,\cM_r,\cE\) act pairwise commutatively on a Hilbert
space \(\cH\), where \(\cE\) is the adversary's algebra. We take a normal
joint state and may pass to a cyclic representation with vector \(\psi\)
and weak closures. There is no spatial decomposition assumption. The
ports use arbitrary word POVMs with finite outcomes. The controllers
draw fresh coins independently of the preparation, send only the local
questions, collect all answers once and use fixed local decoders for
invalid returns. There is no communication between ports, feedback or
postselection on unreported detections. Residual devices remain isolated.
Only the specified transcript leaks. The controllers may disclose all
question coins after collection, including redundant encodings.

Key discussion uses an authenticated public channel. Local and public
randomness are free for key agreement. There is no other initial shared
secret apart from the authentication convention. For expansion a single
trusted controller receives all answers and pays for every random bit.
All logarithms are in base two unless written \(\ln\).

For classical labels \(t\) use positive normal functionals \(f_t\) on
\(\cE\) with their probability weights included. The distance of two
arrays is
\[
  \dist(f,g)=\tfrac12\sum_t\norm{f_t-g_t}_{\cE_*}.
\]
A Hermitian functional has the same norm on self-adjoint contractions,
by a phase choice and passage to the Hermitian part. Pulling back
contractions proves contractivity under normal channels, including
processing controlled by a transcript. Keep the real abort branch.
On pass the ideal output is uniform and independent of the actual public
and side marginal, with identical copies for all key users. This joint
criterion counts disagreement and secrecy together. We never divide by
the pass probability.

\subsection*{Projective form}
For a POVM \((D_j)_j\), let \(V\) be the column of square roots.
It is an isometry, and
\[
 \begin{pmatrix}0&V^*\\ V&I-VV^*\end{pmatrix}
\]
is a self-adjoint unitary. On the lower summand take the coordinate
projections and add the upper summand to one outcome. Conjugation by the
unitary followed by compression to the upper summand gives \(D_j\).
Pad to a common private register for all words at one port. Each word
uses its own unitary with entries in that port's algebra. Distinct
ports' dilations commute and jointly compress to the original statistics
with \(\cE\) retained. Reflection statements for POVMs refer to this
dilation.

\section{Recoverable records and question laws}\label{sec:games}

\begin{definition}[Recoverability]\label{def:rec}
At port \(p\) a question \(x_p\) has a finite nonempty answer alphabet.
For a full question tuple \(x\) read a record \(c_p=c_p(x,a_p)\) from
the local answer \(a_p\). This reading can use all questions after
disclosure. Local answer restrictions are part of the alphabet. Success
is exactly membership of \(c=(c_1,\ldots,c_r)\) in a finite set \(V_x\).
For each \(p\), deletion of component \(p\) must be injective on \(V_x\).
On ignored tuples all records are fixed zeros and the test succeeds.
\end{definition}

For security, complete the support of the game by sampling independently
at the ports with full-support dyadic laws and ignoring unsupported
tuples. Write
\[
 \dcl=\min_{(a_p(\cdot))_p}
  \Pr_x\bigl[(c_p(x,a_p(x_p)))_{p=1}^r\notin V_x\bigr].
\]
This is a finite minimum over deterministic tables. Shared randomness
cannot improve it. Any finite input law with full support on the required
tuples gives the same perfect-play conditions on those tuples. The
numerical gap depends on the law. A dyadic full-support sampler exists
by mapping a sufficiently long uniform bit string onto the alphabet.

\paragraph{Even-input GHZ.}
For \(r\ge3\) use independent fair bits (following the multiparty
parity game of Brassard, Broadbent and Tapp~\cite{BBT03}). If \(\wt(x)\) is even, the XOR
of the output bits must equal \(\wt(x)/2\bmod 2\). Ignore odd tuples.
The original promise restricts to even inputs. With a sign equal to
\((-1)^{a_p}\), use
\[
 \ket{\GHZ_r}=2^{-1/2}(\ket{0}^{\otimes r}+\ket{1}^{\otimes r}),
 \qquad X=\begin{pmatrix}0&1\\1&0\end{pmatrix},\quad
 Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},\quad Y=iXZ.
\]
Measure \(X\) at zero and \(Y\) at one. The product acts on the state by
the required sign for every even input. The all-zero tuple and the three
tuples with two ones among the first three ports have product of target
signs \(-1\), whereas every deterministic response sign occurs an even
number of times.

\paragraph{Mermin--Peres magic square.}
In the Mermin--Peres magic square~\cite{Mermin90,Peres90}, Alice reports a row of three signs of product \(+1\). Bob reports a
column of product \(+1,+1,-1\), respectively. Compare the intersection
signs. Use probabilities \(1/2,1/4,1/4\) on each axis. Multiplying the
six line constraints excludes a scalar solution. The honest array is
\[
 \begin{array}{ccc}
 X_1 & X_2 & X_1X_2\\
 Z_2 & Z_1 & Z_1Z_2\\
 X_1Z_2 & Z_1X_2 & Y_1Y_2
 \end{array}
\]
with subscripts denoting qubits. Each line commutes and has the specified
product by \(XZ=-ZX\). Measure rows and transposed columns on two Bell
pairs. Transferring a matrix across a maximally entangled vector
transposes it, giving matching signs.

\paragraph{Binary linear systems.}
In a binary constraint system of linear equations (BCS)~\cite{CM14}, each equation
requires the product of a set of signs to equal a prescribed sign.
Reduce repeated variables modulo two, delete unused variables and
omit empty tautologies. An impossible empty equation excludes perfect
play. Alice gives a satisfying assignment on her equation, and Bob gives
the sign of his variable. Compare the readings on incidences and ignore
nonincidences. With at least one incidence and feasible local constraints,
a perfect classical table is equivalent to a scalar solution.

\subsection*{The grid}
Fix a prime \(k\ge r\). A block consists of \(m=k^2\) cells
\((a,b)\in\F_k^2\). Each port receives a list of \(k\) independently
sampled labels. The slots used in one cell are
\[
            a,\quad b,\quad b+a,\quad\ldots,\quad b+(r-2)a .
\]
Any two slot maps determine the cell since the corresponding linear
system is invertible. Thus two distinct cells share a slot at at most
one port. An ordinary product with a separate slot per cell also has
this separation property. The device receives its list and returns
one answer for each cell. A single failed cell makes a failed block.

Sample \(N\) independent blocks of questions. Each port receives one
word for all \(T=mN\) cells. Only the honest construction uses fresh
copies of a strategy. For fixed game and \(r\) a grid costs \(h=O(k)\)
uniform bits, including unused distinctions in a sampler and a possible
constant-size choice of port. Hence \(h/m\) can be made small at fixed
large \(k\). Reusing a slot in the test places no restriction on the
devices' responses at that slot.

\section{Rigidity of the tested algebra}\label{sec:rigidity}
\subsection{Copying a record}\label{sec:copy}

\begin{lemma}[Commutation across cells]\label{lem:copy}
In a perfect independent-input strategy with separated slots, each
checked record projection at a fixed cell and question tuple has a
representative independent of the rest of the local word on the tested
cyclic space. The local vector states there are faithful traces on the
checked algebras. At a given port, the algebras of distinct cells commute.
\end{lemma}

\begin{proof}
Fix a port, cell, full cell question \(x\) and record value. Let \(A\)
be the projection selecting that value in any local word with the
prescribed slot. At the other ports, recover the omitted record from a
compatible completion and let \(D\) select the same value, using a
default when recovery is undefined. The projections commute and
disagreement has zero probability, so \(A\psi=D\psi\). Two versions of
\(A\) have a common remote completion. They agree on \(\psi\), as do
the corresponding signs. Replacing the rightmost letter first shows
that a local product on \(\psi\) agrees with the reversed product of
its remote copies.

Let \(\cK\) be the closed cyclic space of all checked projections and
\(\cE\) generated by \(\psi\). These algebras reduce \(\cK\). For the
checked algebra \(M_p\) at one port and a local word \(B\),
\[
 \ip{\psi}{AB\psi}=\ip{D\psi}{B\psi}=\ip{\psi}{BA\psi}.
\]
Linearity, multiplication and separate weak continuity give traciality.
If a local operator annihilates \(\psi\), reversed copies show that it
annihilates every local word on \(\psi\). It also commutes with other
ports and \(\cE\), so it vanishes on \(\cK\). This proves faithfulness
and promotes equality of versions to operator equality there.

For two cells at distinct local slots choose versions in a single
measurement. If the slots coincide, all remote slots are distinct.
Choose simultaneous remote versions. Their recovered projections
commute even for different hypothetical inputs at \(p\). Reverse both
orders on \(\psi\) and lift the resulting equality to \(\cK\).
\end{proof}

\paragraph{Finite word estimates.}
Let \(e\) be the block fault probability and \(q_*>0\) the smallest
probability of a complete supported question choice. A sign and its
copy differ on \(\psi\) in norm by at most
\(u_*=2\sqrt{e/q_*}\), since squared norm is four times disagreement.
Two versions differ by at most \(2u_*\). Reversing a suffix of length
\(l\) costs at most \(lu_*\). A difference of signed words of norm
\(v\) on \(\psi\) therefore costs at most \(v+2lu_*\) before that suffix,
by moving the suffix to the remote ports and back. A unitary prefix
preserves the norm. For the commutation above, two simultaneous local
replacements cost at most \(2u_*+4u_*\) per order. Remote reversal
costs at most \(2u_*\) per order. For mean cell loss \(\varepsilon\)
one may use \(e\le m\varepsilon\), or \(t\varepsilon\) for an ordinary
\(t\)-fold product. These bounds depend on the parallel size.

\subsection{Linear systems and the incidence law}\label{sec:bcs}

For a single cell, the correspondence between perfect commuting-operator
strategies and operator solutions of the underlying linear system goes
back to Cleve, Liu and Slofstra~\cite{CLS17}, and trace-uniqueness
criteria for BCS self-testing were developed by Zhao~\cite{Zhao24}.
Here we establish the parallel trace classification across separated
cells for all traces on the solution \(C^*\)-algebra.

\begin{proposition}[Trace classification]\label{prop:bcs}
For the independent-input equation game on separated cells, the joint
tested moments of perfect play are exactly those obtained from traces
on the unital solution \(C^*\)-algebra with commuting copies across
cells. Assuming existence, the moments are unique at every size if and
only if the single-cell trace is unique. A unique trace with
finite-dimensional cyclic image gives a state and measurement self-test.
\end{proposition}

\begin{proof}
The variable signs \(U_{s,j}\) at cell \(s\) are reflections. Different
equations containing variable \(j\) have the same Bob copy. Within an
equation its signs commute and multiply to the prescribed sign by a
single Alice measurement. Impose these relations and commutation
between different cells in the universal algebra. By
Lemma~\ref{lem:copy}, one evaluates Alice and Bob words by moving the
Bob word onto the right of the Alice word in reverse order and applying
a trace. Inserting a positive effect of \(\cE\) gives a positive tracial
functional by the same argument.

Conversely, quotient null vectors in the trace Hilbert space and use
left and right multiplication. Right multiplication by a reflection
is a bounded self-adjoint unitary. Each equation has joint spectral
projections, and the identity vector identifies the two copies.
This realizes every trace. In particular, a single-cell trace is
equivalent to perfect commuting play. Traces on several cells can be
correlated.

Distinct traces differ on a polynomial by density, proving necessity
already at one cell. For sufficiency insert a positive side effect and
a positive element generated by the other Alice cells. Their product
commutes with the chosen cell and its Bob copies. The resulting
functional on that cell is tracial and hence its mass times the unique
trace. Linearity and recursion after transferring Bob words factor all
moments across cells and the side. These moments include products from
incompatible settings and contain more information than one run's law.

If the unique trace has finite-dimensional cyclic image, the image is
one full matrix algebra \(M_D\). A nontrivial central projection would
split the faithful trace. Choose polynomials representing all matrix
units, possible by finite dimensionality. Their identities hold on
\(\cK\) by faithfulness. Reverse the polynomials and transpose the
indices for Bob. For each cell and each port the column
\[
       v\longmapsto\sum_{j=0}^{D-1}\ket{j}\otimes e_{0j}v
\]
is isometric on \(\cK\) and intertwines the matrix units with the
register action. Different cells commute. On the extracted registers
each Alice matrix agrees on the vector with its transpose at Bob.
Diagonal units force matching indices and off-diagonal units equate
the residual coefficients. This gives one maximally entangled
\(D\)-dimensional pair per cell.

For stability, replace a polynomial column \(V\) by
\(V'=V\max(I,V^*V)^{-1/2}\) using functional calculus and append the
flagged row \((I-V'^*V')^{1/2}\). The resulting isometry agrees with
the exact column on \(\cK\) in perfect play. Its entries use continuous
functions of uniformly bounded operators. The compactness argument in
Section~\ref{sec:promise} gives fixed-size stability for this extraction
and for any fixed finite list of unique moments. Uniqueness in infinite
dimension alone gives no matrix extraction here.
\end{proof}

\paragraph{Incident pairs only.}
For the ordinary \(t\)-fold incidence game give full support to products
of incidences. First assume the incidence graph is connected after
deleting isolated vertices. Fix the tested incidence. In another
coordinate join two Alice contexts by a path of equations whose
neighbors share a variable. At each step choose a common compatible
Bob question, keeping the other coordinates fixed. This identifies
the two versions on \(\psi\). Vary one coordinate at a time and use the
dual paths for Bob. At the tested coordinate change the equation
through the given variable. Distinct coordinates now have simultaneous
versions, giving the same relations. For disconnected graphs condition
on the vector of components known to both players. The argument holds
within each component pattern, with no identification across patterns.
Finite path lengths multiply the fixed-size error constants.

\subsection{The square and independent-input GHZ}\label{sec:pauli}

\begin{theorem}[Pauli measurements on separated cells]\label{thm:Pauli}
At perfect score, local isometries extract two Bell pairs per square
cell or one \(r\)-party GHZ state per GHZ cell and intertwine the
indicated measurements on the vector. The finite registers factor
from a residual vector carrying \(\cE\). For a fixed test and size the
state and measurement-action errors are \(O(\sqrt e)\).
\end{theorem}

\begin{proof}
Write the three rows of the square as \((A,B,E_0),(C,D,F),(G,H,I_0)\).
The rows give \(E_0=AB,\ F=CD,\ I_0=GH\). The transferred columns give
\(G=s_1AC,\ H=s_2BD,\ I_0=s_3E_0F\), where \(s_1s_2s_3=-1\).
Comparing and cancelling \(A,D\) yields \(CB=-BC\). Interchanging
columns one and two gives \(DA=-AD\). Every other pair among
\(A,B,C,D\) commutes. Thus \((A,D),(B,C)\) are Pauli pairs. Reversal
gives the same conclusion at Bob. The remaining signs are the line
products, transposed on the opposite side.

For GHZ the measured sign at a fixed local bit does not use the remote
questions. Every bit has an even completion, so copying on even tuples
identifies its representative even when a cell is ignored. At one
cell write \(X_p,Y_p\) for the measured signs and \(C_p=Y_pX_p\).
The zero-input product fixes \(\psi\). The tuple with ones at \(p,q\)
gives \(C_pC_q\psi=-\psi\). For distinct \(p,q,l\), multiply the
relations for \(pq,pl\) by the inverse for \(ql\). Operators at different
ports commute, so \(C_p^2\psi=-\psi\). On \(\cK\), \(X_p,Y_p\)
anticommute and \(Z_p=iY_pX_p\) is a reflection anticommuting with \(X_p\).
The stabilizers are
\[
          \Bigl(\prod_p X_p\Bigr)\psi=\psi,\qquad Z_p Z_q\psi=\psi .
\]

At each port list all Pauli pairs \((X_j,Z_j)\). With fixed product
orders and bit vectors \(s\), put
\[
 P_s=\prod_j\frac{I+(-1)^{s_j}Z_j}{2},\qquad X^s=\prod_j X_j^{s_j},
 \qquad v\longmapsto \sum_s\ket{s}\otimes X^sP_s v .
\]
Even in imperfect play \(Z_j=iY_jX_j\) is unitary. The factors
\(K_\pm=(I\pm Z_j)/2\) obey \(K_+^*K_++K_-^*K_-=I\).
Summing nested squared norms proves isometry without assuming these
factors are projections away from perfect play. Coefficients at distinct
ports commute. Append the registers on the common Hilbert space,
intertwining \(\cE\). In exact play \(Z_j\) acts diagonally and
\(P_sX_j=X_jP_{s\oplus e_j}\) gives bit flips. For the square the
stabilizers \(XX,ZZ\) fix each Bell pair. For GHZ equal \(Z\) signs
leave the two constant strings in each cell and the all-\(X\) product
equates their amplitudes.

For the error assertion use the word estimates of
Section~\ref{sec:copy}. A line identity uses simultaneous versions or
at most three copies. Square cancellation uses unitary left multiplication
and removal of a right suffix by its copy. Telescope the three GHZ
relations on \(\psi\), noting that inversion preserves their error.
Multiplying \((YX)^2+I\) on the left by \(XY\) bounds \(YX+XY\).
Expand each split in the isometry. In each resulting monomial commute
other ports to the left and reduce the local word to fixed Pauli order
by adjacent exchanges and cancellations. The suffix estimate applies
at each exchange. The two intertwining expressions then have identical
coefficients by the exact Pauli rules, with total error \(O(u_*)\)
over finitely many terms. Expanding line projections and whole answer
words gives the corresponding outcome bounds. The extracted vector has
\(O(u_*)\) defect for each ideal stabilizer. The projection off the
common positive space of the commuting stabilizers is bounded by the
sum of their negative projections, so the squared projection error is
\(O(u_*^2)\). Normalizing costs at most twice the projection error for
small \(u_*\).
\end{proof}

For each fixed input, all square intersection bits are independent and
fair against \(\cE\) because each array entry is traceless. On every even
GHZ cell the first \(r-1\) bits are uniform against \(\cE\), independently
over cells, and the last is determined by parity. Every proper nonempty
product of \(X,Y\) signs has zero GHZ expectation. Odd-cell records
are zeros.

\subsection{The original parallel GHZ promise}\label{sec:promise}

\begin{theorem}[Rigidity under the even promise]\label{thm:promise}
Let \(G=\F_2^t\), and give full support to the tuples
\((x_p)_p\in G^r\) with \(\bigoplus_p x_p=0\). Perfect success extracts
\(t\) GHZ states and gives a uniform distribution on the legal answer
tuples independent of \(\cE\) at every supported input. At fixed \(t\)
both errors vanish uniformly with loss. Arbitrary word measurements
need not identify the individual coordinate observables under this
promise.
\end{theorem}

\begin{proof}
For \(h\in G\) let \(A_{p,h}(x)\) be the sign of the dot product of
\(h\) with port \(p\)'s answer at \(x\), and set \(B_{p,h}=A_{p,h}(0)\).
At each input these characters represent \(G\). Each has a remote copy
on any compatible tuple by parity. The cyclic space and faithful local
traces of Section~\ref{sec:copy} therefore apply without identifying
different inputs. Each simultaneous product \(\prod_p B_{p,h}\) fixes
\(\psi\).

For each \(h\ne0\) choose a common index \(j\) with \(h_j=1\) and put
\(C_{p,h}=A_{p,h}(e_j)B_{p,h}\). Tuples with \(e_j\) at exactly two
ports give \(C_{p,h}C_{q,h}\psi=-\psi\). The three-pair argument yields
\(C_{p,h}^2=-I\) on \(\cK\). Thus \(D_{p,h}=iC_{p,h}\) is a reflection
anticommuting with \(B_{p,h}\) and agrees on \(\psi\) at every port.
Consider all
\[
       D_{p,h,g}=B_{p,g}D_{p,h}B_{p,g},\qquad g\in G .
\]
They too agree across ports on \(\psi\), by conjugating with the
simultaneous \(B\) stabilizer. Two such signs at \(p\) commute on
\(\psi\). Replace the right one by its copy at \(q\), commute it left,
and replace the other by its copy at a third port \(l\). Reversing the
order uses the same two commuting copies. Faithfulness lifts the
identity to \(\cK\).

The joint sign labels \(z=(z(h,g))_{h\ne0,g\in G}\) coincide at all
ports on \(\psi\). Conjugating by \(B_{p,u}\) shifts the second index
by \(u\). The action on labels is free because
\(z(h,g+h)=-z(h,g)\). In particular, shift \(u\ne0\) interchanges the
opposite entries at \((u,0),(u,u)\). Choose common orbit representatives
and write each label as an orbit and its unique shift \(a\) from the
representative. Sum projections with shift \(a\) to get \(P_{p,a}\).
Then \(B_{p,u}\) sends sector \(a\) to \(a+u\). Use the local isometry
\[
        v\longmapsto\sum_{a\in G}\ket{a}\otimes B_{p,a}P_{p,a}v .
\]
Only constant register tuples survive on \(\psi\), and their residual
coefficients coincide by the simultaneous \(B\) stabilizers. This
extracts \(t\) GHZ states with the zero-input characters acting as bit
flips. For masks \(h_p\) that are not all equal the product of the
\(B_{p,h_p}\) shifts equal sectors to unequal ones. Its pairing with every
side test is zero. Equal masks have the prescribed parity. Fourier
inversion on \(G^r\) proves the distribution assertion at zero input.

For a promised base point \(x^0\), translate the local inputs by
\(x_p^0\), add the componentwise product of \(x_p^0\) and the new input
to the local answer, and add the target parity at \(x^0\) to one
port's answer. For even columns \(x,y\),
\[
 \frac{\wt(x\oplus y)}2
 \equiv\frac{\wt(x)}2+\frac{\wt(y)}2+x\cdot y\pmod 2 .
\]
This gives another perfect strategy and transfers the law at zero to
\(x^0\). The state extraction already used only the original strategy.
Appendix~\ref{sec:limits} exhibits the measurement ambiguity.

\paragraph{An isometry defined at every loss.}
Use all formal labels obeying the sign identities above, with the same
choice of representatives. For each conjugate of \(iC\) form its
Hermitian part \(H\) and use the two operators
\(\sqrt{(I\pm H)/2}\). Record the branches of their ordered products in
a fixed order. This gives an isometry. For allowed labels store the
pair (shift, orbit) and apply \(B_{p,a}\) on the branch of shift \(a\).
Give other labels distinct residual flags and shift zero. In perfect
play the branches reduce to joint spectral projections on \(\cK\).
Orbit flags preserve equality of residual coefficients since simultaneous
shifts preserve the orbit.

\paragraph{Compactness at fixed size.}
If an error persisted along losses tending to zero, pass to a diagonal
subsequence of all word expectations in the finite list of measurement
generators. For a distribution norm include one side contraction per
classical label approaching the witnessing pairing. The limiting
moments define a positive normalized functional on polynomials.
Boundedness of each generator in the cyclic construction follows by
passing its squared norm inequality on every polynomial vector to the
limit. Relations and commutations pass in the same way. Uniform
polynomial approximation on compact intervals passes continuous
functional calculus, in particular the square roots above. The limiting
vector state is normal on the generated von Neumann algebras and has
zero loss. A positive squared error of projection off the target state
or a nonzero witnessed distribution error contradicts the exact result.
This also justifies the continuous isometries in
Proposition~\ref{prop:bcs}.
\end{proof}

\section{Entropy at perfect score without uniqueness}\label{sec:perfect}

A block uses a uniform \(h\)-bit input string \(u\), including unused
encodings. The local lists are functions of disjoint parts of this
string. Any extra independent selector goes only to the controller.
Write \(W\) for a \(b\)-bit function of the records and \(u\).

\begin{definition}[Perfect-block entropy condition]\label{def:entropy}
For \(0<R\le b\), require that every perfect strategy's unfiltered
\((u,W)\) array of side functionals belong to the closed convex hull in
sum norm of the arrays
\[
     2^{-h}p_u(w)\sigma,\qquad
     g_u=-\log\max_w p_u(w),\qquad 2^{-h}\sum_u g_u\ge R .
\]
Here \(\sigma\) is a side state common to the inputs in one term.
The distributions and state may vary from term to term.
\end{definition}

The average of the logarithms permits an input with no scored cells.
For the square take \(b=R=m\) with Alice's intersection bits. For GHZ
let \(g=r-1\). Take the first \(g\) bits in each cell, with zeros on
ignored tuples, giving \(b=gm\). Keeping all \(r\) bits gives \(b=rm\)
with the same conditional maximum probability because the last bit is
determined on success. In both cases \(R=gm/2\), since \(g_u\) is \(g\)
times the number of even cells and each cell is even with probability
\(1/2\).

\subsection{Central averages}\label{sec:center}

Let \(M_{p,s}\) be the algebra of the checked projections of cell \(s\)
at port \(p\) on \(\cK\). For a projection \(A\) there, take the point
of minimum Hilbert norm in the closed convex hull of its unitary
conjugates for the trace inner product
\(\ip{U}{V}=\ip{\psi}{U^*V\psi}\). The parallelogram identity gives
uniqueness and conjugation is isometric, so the point is fixed under
all conjugations. Convex approximants are positive contractions.
A weak operator cluster point in \(M_{p,s}\) represents this same trace
Hilbert vector. Faithfulness makes it central and unique. Denote it
by \(Z(A)\). Its pairings with all central elements equal those of \(A\),
so the averages of a partition of unity sum to one.

Let \(L_p\) be generated by all the cell centers, \(\cE\) and \(M_p\).
A generator \(A\) of \(M_p\) has a remote copy commuting with \(L_p\).
Consequently \(\ip{\psi}{AY\psi}=\ip{\psi}{YA\psi}\) for \(Y\in L_p\),
and multiplication and weak closure extend this to every \(A\in M_p\).
If \(Y\) commutes with \(M_{p,s}\), conjugating a projection from that
cell by a unitary of the cell preserves its pairing with \(Y\). Pass
to the bounded weak cluster point. In particular, for one projection
\(A_s\) per cell at the \emph{same} port, any joint central spectral
projection \(C_0\) and a side contraction \(F\), repeated replacement gives
\begin{equation}\label{eq:center}
 \ip{\psi}{C_0 F\Bigl(\prod_s A_s\Bigr)\psi}
   =\ip{\psi}{C_0 F\Bigl(\prod_s Z(A_s)\Bigr)\psi}.
\end{equation}
Other cells at this port commute with the cell being averaged. The
identity makes no replacement inside arbitrary correlations with remote
answers.

All these central averages commute with each other and with the checked
algebras and \(\cE\). Partition their joint spectra into finitely many
boxes of mesh \(\epsilon\). For a box of positive mass use
\(C_0\psi/\norm{C_0\psi}\). Let \(\pi_{p,s,x}\) be its marginal record
law for the given cell question. Its probabilities are the box means
of the central averages. For a fixed \(p,u\), each factor on the right
of \eqref{eq:center} differs from its mean on the box by at most
\(\epsilon\). Telescoping the contractions shows that the functional for
each word in the normalized box differs by at most \(m\epsilon\) in dual
norm from the product of its marginal probabilities times the box side
state. There are finitely many words for a fixed grid. Summing with
the box masses and taking \(\epsilon\) to zero gives the required
mixture approximation once the entropy of each product is bounded.
This argument needs no disintegration over factors.

\subsection{From a classical gap to entropy}\label{sec:gap}
\begin{proposition}\label{prop:gap}
For every recoverable test with a perfect commuting strategy and
\(\dcl>0\), the entire record word of one independently chosen port
satisfies Definition~\ref{def:entropy} with \(R=m\nu_0\dcl/2\).
For two ports a recoding gives \(R=m\dcl/2\) without selection.
\end{proposition}
\begin{proof}
Within any positive-mass box the records at a cell are supported on
\(V_x\), by multiplying the perfect constraints by \(C_0\). For each
local question fix a completion of the other local slots and sample a
full answer in the box vector at that completion. This gives legal
answer distributions even if unchecked answer projections fail to
preserve \(\cK\). Version independence gives exactly the coarse marginals
\(\pi_{p,s,x}\). Sample the answer tables independently across ports.
Compare their records at \(x\) to an independent draw of the perfect
joint tuple in the box. The probability of a discrepancy at \(p\) is
\[
  1-\sum_c\pi_{p,s,x}(c)^2\le 2\bigl(1-\max_c\pi_{p,s,x}(c)\bigr).
\]
An invalid tuple must differ from the valid draw somewhere. The table
loss averaged over all draws is at least \(\dcl\). Thus in each box and
cell,
\begin{equation}\label{eq:gap}
   \sum_p \E_x\bigl[1-\max_c\pi_{p,s,x}(c)\bigr]\ge \dcl/2 .
\end{equation}
Choose one port per block with independent dyadic probabilities at least
\(\nu_0\), counting its coins in \(h\). Encode its \(m\) records
injectively with fixed padding per cell. The same boxes work for all
selector values. Product maxima multiply, and \(-\log v\ge1-v\) on
\((0,1]\). Summing \eqref{eq:gap} over cells and averaging the choice
proves the first assertion. Only cell marginals enter this sum.

For two ports, the valid pairs at each \(x\) form a partial matching.
Assign each edge a distinct common symbol readable from either endpoint
after disclosure. Assign unmatched endpoints distinct extra symbols,
disjoint between sides. This recoding is injective on each side and
preserves the checked projections and \(\dcl\). Success is now equality.
The common marginal is \(\pi\) and independent tables disagree with
probability \(1-\sum_c\pi(c)^2\). Its average is at least \(\dcl\) and
at most twice the average deficit of the largest probability. Use
Alice's record. For a BCS this uses \(b=m\), even when some variables
are deterministic in every component.
\end{proof}

\section{Parallel entropy with public questions}\label{sec:entropy}

Let \(C=h+b\), choose \(1\le d\le R/16\) and increase the fixed block
size if necessary. Write \(H_0=(R-4d)N\). In this section \(u,w\)
also denote the full strings of \(N\) block labels, with lengths
\(hN,bN\) when used for the final array.

\begin{theorem}[Domination after smoothing]\label{thm:smooth}
For a recoverable block satisfying Definition~\ref{def:entropy}, there
are \(\eta,\nu>0\) depending only on the block and \(d\) with the following
property. Let \(\sigma\) be the initial side state. Retain all raw words,
including those in faulty blocks, on the event of at most
\(\floor{\eta N}\) faulty blocks or any subevent. For the resulting
subnormalized side array \(\rho_{u,w}\) there is a positive normal array
\(\tau_{u,w}\) satisfying
\begin{equation}\label{eq:dom}
 \begin{aligned}
   \tau_{u,w}&\le 2^{-hN-H_0}\sigma,&
       \sum_{u,w}\tau_{u,w}(I)&\le4,\\
   \dist(\rho,\tau)&\le\tfrac32\sqrt{\Delta_N},&
       \Delta_N&=\min\{1,2(N+1)\exp(-\nu N/2)\}.
 \end{aligned}
\end{equation}
This holds for arbitrary local word measurements.
\end{theorem}

The reference input is uniform even when the passing input is biased.
A side POVM for guessing \(w\) given \(u\) has success mass at most
\(2^{-H_0}+3\sqrt{\Delta_N}\). Indeed, its effects sum to the identity
at each \(u\), and the error of the pairing is at most the sum norm.
The stronger array result lets us pay for smoothing only once in a
multi-bit extraction. We first derive two estimates, then prove a
one-block inequality, reconstruct the block inside a parallel
measurement and bound the final array by positive tests.

\subsection{Two Hilbert space estimates}\label{sec:hilbert}

\begin{lemma}[Local change of vector]\label{lem:change}
Let \(M\) be a von Neumann algebra on \(\cH\) and write
\(\omega_v(X)=\ip{v}{Xv}\). For \(v,w\in\cH\) there is a unitary
\(U\in M_2(M)\) acting with a private two-dimensional register such that
\begin{equation}\label{eq:move}
      \norm{U(v,0)-(w,0)}^2
        \le 2\norm{(\omega_v-\omega_w)|_{M'}} .
\end{equation}
Here \(M'\) is the full commutant.
\end{lemma}

\begin{proof}
On \(M'\) decompose the difference as \(f_+-f_-\) with positive parts
of total mass equal to the norm. For completeness, the convex hull of
states and their negatives is weak-star compact by grouping the two
signs. Its support function on self-adjoint elements is the norm.
Real separation gives the asserted decomposition in the Hermitian
dual unit ball after scaling. Normality of these auxiliary parts is
unnecessary.

Set \(\Omega=\omega_v+f_-=\omega_w+f_+\) on \(M'\), suppressing
restrictions. In its cyclic representation with vector \(\xi\),
\(0\le f\le\Omega\) is represented by \(H_f^{1/2}\xi\) for a commutant
contraction \(0\le H_f\le I\). In fact the form \(f(x^*y)\) on cyclic
classes is bounded by domination and Cauchy--Schwarz. Moving a left
multiplier across the form gives commutation. The operators \(H_f\)
are additive for sums dominated by \(\Omega\). By
\((1-\sqrt t)^2\le1-t\) on \([0,1]\), the representatives of
\(\omega_v,\omega_w\) have squared distances from \(\xi\) at most
\(f_-(I),f_+(I)\), respectively. Their squared distance from each
other is at most twice the sum.

Intertwine the \(M'\)-cyclic space of \(v\) isometrically with that of
its representative, extending by zero on the reducing complement.
Do the same for \(w\). The adjoint of the second map times the first is
a contraction \(J\in M\) by the bicommutant theorem, with
\(\ip{w}{Jv}\) equal to the pairing of the representatives. Use
\[
 U=\begin{pmatrix}
     J&(I-JJ^*)^{1/2}\\
     (I-J^*J)^{1/2}&-J^*
    \end{pmatrix}.
\]
Unitarity follows by polynomial approximation from
\(J(J^*J)=(JJ^*)J\). Expanding the squared distance gives
\eqref{eq:move}.
\end{proof}

\begin{lemma}[Product questions under restriction]\label{lem:restrict}
Let \(q=\prod_i q_i\) be a finite product law. Suppose
\(0\le a_x\le q(x)\sigma_0\), where \(\sigma_0(I)=D\).
Put \(a=\sum_x a_x\), \(v=a(I)\), \(a_{i,y}=\sum_{x:x_i=y}a_x\).
Then, with value zero for \(v=0\),
\begin{equation}\label{eq:product}
   \sum_i\left(\sum_y\norm{a_{i,y}-q_i(y)a}\right)^2
                 \le 24v^2\ln(D/v).
\end{equation}
\end{lemma}

\begin{proof}
Assume \(v>0\). Choose self-adjoint contractions \(H_{i,y}\) approaching
the indicated norms with nonnegative pairings. Put
\(Z_i(y)=H_{i,y}-\E_{z\sim q_i}H_{i,z}\).
Their means \(\mu_i\) in the normalized classical-side state
\((a_x/v)_x\) approach the inner sums divided by \(v\) and lie in
\([0,2]\). For \(0\le t_i\le1/2\), scalar Jensen on the spectral law of
the sum and domination give
\[
 \begin{aligned}
  \exp\Bigl(\sum_i t_i\mu_i\Bigr)
  &\le v^{-1}\sigma_0\Bigl(\E_q\exp\Bigl(\sum_i t_i Z_i(x_i)\Bigr)\Bigr)\\
  &\le (D/v)\prod_i\bigl(\exp(2t_i)-2t_i\bigr)
   \le (D/v)\exp\Bigl(6\sum_i t_i^2\Bigr).
 \end{aligned}
\]
In the norm-convergent expansion each ordered word with a singleton
index has mean zero by independence and centering. Bound the others
in norm by counting permutations of the multiplicities and using
\(\norm{Z_i}\le2\). The exponential remainder at \(2t_i\le1\) gives
the last bound. Taking \(t_i=\mu_i/12\), applying \(\ln\) and passing
to the norm witnesses proves \eqref{eq:product}. The tests need not
be jointly measurable.
\end{proof}

\subsection{A one-block inequality}\label{sec:oneblock}

Put \(\theta=d/C\), \(L=\ceil{(1-\theta)N}\). Fix temporarily a set
\(B\) of \(\floor{\eta N}\) exempt blocks with \(\eta\le\theta/2\).
Require success outside \(B\) and impose no condition within it.
For analysis order the nonexempt indices uniformly at random, then
place \(B\) last. At least \(L\) indices are nonexempt. The controller
uses no randomness for this order.

Given side effects \(F_{u,w}\) on complete labels, define \(A_t\) for
a partial label \(t\) by averaging the effects as follows. Independently
keep each specified label with probability \(1/2\) and otherwise replace
it by a uniform \(C\)-bit label. Fill unspecified positions uniformly.
The result depends only on the positions and specified values. If
\(z=(u,w)\) labels the next block then
\[
      2^{-C}\sum_z A_{t,z}=A_t,\qquad
      A_t/2\le A_{t,z}\le 2^C A_t.
\]
Use a regularizer \(\zeta>0\). At depth \(j\) define
\[
 \begin{aligned}
   \gamma_j&=(b-R+3d)N-(b-R+d)\min(j,L)-C\max(j-L,0),\\
   H_t&=2^{\gamma_j}(A_t+\zeta I),\\
   P(H)&=H^a(I+H^a)^{-1},\qquad W(H)=H^a(I+H^a)^{-2}.
 \end{aligned}
\]
Here \(0<a<1\) will be fixed below. Write \(P_t=P(H_t)\) and
\(W_t=W(H_t)\). This operator \(W_t\) is a weight, distinct from the
classical record function \(W\).

\paragraph{Order estimates.}
The maps \(H\mapsto H^a\) and \(P\) are operator increasing and concave.
Inversion reverses order by congruence and is convex by averaging
positive block matrices with diagonal \(H,H^{-1}\) and off-diagonal
identities, then taking the Schur complement. Hence \(H(H+sI)^{-1}\)
is increasing and concave. Integrate against \(s^{a-1}\,ds\) on
\((0,\infty)\) and normalize at \(I\) to obtain \(H^a\) by substitution.
Composition with \(I-(I+H)^{-1}\) gives \(P\).
For \(H/v\le J\le vH\), \(v\ge1\), one has
\begin{equation}\label{eq:comparison}
 \begin{aligned}
     v^{-a}W(H)&\le W(J)\le v^aW(H),\\
     -(v^a-1)W(H)&\le P(J)-P(H)\le(v^a-1)W(H).
 \end{aligned}
\end{equation}
For \(W\) invert \(2I+H^a+H^{-a}\). For \(P\) bracket between
\(P(H/v)\) and \(P(vH)\) and compare scalar functions. For every
\(\lambda>0\) we also have
\[
             P(\lambda H)-P(H)\le(\lambda^a-1)W(H).
\]
Indeed the ratio to \(W(H)\) at \(x=H^a\) is
\((\lambda^a-1)(1+x)/(1+\lambda^a x)\), bounded above by
\(\lambda^a-1\) on either side of one.

\paragraph{Averaging public inputs.}
At an early step \(j<L\),
\(2^{-C-1}H_t\le H_{t,z}\le2^C H_t\). Define
\[
       Y_z=a^{-1}W_t^{-1/2}(P_{t,z}-P_t)W_t^{-1/2}.
\]
For \(a\le d/[16(C+1)^2]\), \eqref{eq:comparison} and
\(2^s-1\le s\) on \([0,1]\) give
\(\norm{Y_z}\le C+1\) and \(W_{t,z}\ge W_t/2\).
For every scalar family \(p_u\) in Definition~\ref{def:entropy},
\begin{equation}\label{eq:neg}
            2^{-h}\sum_u\sum_w p_u(w)Y_{u,w}\le -(d/4)I .
\end{equation}
To prove this, average first over raw labels at each fixed \(u\),
cancelling the early depth multiplier. Define
\[
   J_u=2^{b-R+d}2^{-b}\sum_w H_{t,(u,w)},\qquad
   2^{-h}\sum_u J_u=H_t,\qquad H_t/2\le J_u\le2^hH_t .
\]
The lower bound uses the replacement probability and the upper bound
uses the average. Now
\[
       \sum_w p_u(w)H_{t,(u,w)}\le2^{R-d-g_u}J_u.
\]
For \(s_u=R-d-g_u\) we have \(\lvert s_u\rvert\le b\).
Concavity, monotonicity and the scalar comparison bound the \(p_u\)
average of child potentials by
\(P(J_u)+(2^{a s_u}-1)W(J_u)\).
Averaging the first term uniformly gives at most \(P_t\).
For the signed second term, \eqref{eq:comparison} yields
\[
 \norm{W_t^{-1/2}W(J_u)W_t^{-1/2}-I}\le 2^{a(C+1)}-1\le a(C+1).
\]
Also \(\lvert 2^{a s_u}-1\rvert\le ab\) and
\(\lvert 2^x-1-x\ln 2\rvert\le x^2\) for \(\lvert x\rvert\le1\).
After averaging, applying the congruence and dividing by \(a\),
the left side of \eqref{eq:neg} is at most
\[
        [-d\ln 2+ab^2+ab(C+1)]I\le-(d/4)I,
\]
since \(\E_u g_u\ge R\). The intermediate operators \(J_u\) control
the dependence between input quality and the tested operator.

\paragraph{A uniform threshold.}
Consider all self-adjoint side families \(Y_z\) of norm at most \(C+1\)
satisfying \eqref{eq:neg} for the whole scalar class. This set of
constraints is independent of \(a\). Every perfect strategy has
unfiltered expected pairing with \(Y_{u,W}\) at most \(-d/4\) by
Definition~\ref{def:entropy}. There exists \(\varepsilon_0>0\) such
that loss at most \(\varepsilon_0\) implies pairing at most \(-d/8\).
Otherwise use the limiting moments of Section~\ref{sec:promise} for
the measurements and the finitely many side operators. For every
scalar family, \eqref{eq:neg} passes on all polynomial vectors along
the same subsequence. The limiting side operators generate an algebra
commuting with the ports. The resulting perfect strategy contradicts
the bound.

For rational parameters this argument specifies a terminating search.
At level \(l\) use moments of words of length at most \(2l\) in the
measurement projections and \(Y_z\), starting above the degrees used
in probabilities and pairings. Require normalization, conjugate
symmetry, a positive moment matrix through degree \(l\), measurement
and commutation relations with all available prefixes and suffixes,
and absolute bounds on moments by products of generator bounds.
Test positivity of \((C+1)^2 I-Y_z^2\) and of the right side of
\eqref{eq:neg} minus its left side on polynomial vectors of degree at
most \(l-1\). Quantify universally over probability arrays with
\(\prod_u\max_w p_u(w)\le 2^{-2^hR}\), an algebraic condition for
rational \(R\). Impose loss at most \(1/l\) and pairing at least
\(-d/8\). Splitting complex entries into real and imaginary parts gives
finite real polynomial conditions decidable by quantifier elimination
over real closed fields~\cite{Tarski}. Feasibility at arbitrarily high
levels would give the forbidden limit by diagonal compactness. The
first infeasible level permits \(\varepsilon_0=1/l\). This is an
existence argument for parameters under the hypotheses, with no
claim of practical computation or of deciding perfect play.

Choose
\[
 0<a\le\min\left\{\frac d{16(C+1)^2},
                  \frac{\varepsilon_0}{8(C+1)}\right\},\qquad
 \kappa=ad/8 .
\]
For any legal one-block strategy of mass \(v\) and failure mass \(f\),
the unfiltered pairing scaled by the mass satisfies
\begin{equation}\label{eq:penalty}
              \E[aY_{u,W}]-f/2\le-\kappa v .
\end{equation}
For \(f\le\varepsilon_0v\) use the threshold. Otherwise the left
side is at most \(a(C+1)v-f/2\le-3\varepsilon_0v/8\le-\kappa v\).
Choosing \(a\) last keeps the threshold independent of the increment.

\subsection{Reconstructing a block inside a word measurement}\label{sec:prefix}

A surviving prefix specifies all exposed inputs and the \emph{whole}
valid record tuple in those blocks. Distinct record prefixes may give
the same raw word. The potential uses only the exposed inputs and raw
words. Let \(\Phi_j\) be the sum of the evaluations of \(P_t\) on
unnormalized surviving prefixes at depth \(j\), averaged over the
analysis order. Let \(R_j\) be the corresponding evaluation of \(W_t\).
All prefix events refer to the original experiment.

Fix \(j<L\), the ordered exposed indices and their inputs. Superpose
the remaining local input lists with square-root probabilities in
orthogonal private registers, independently over blocks and ports.
Each port controls its original projective word measurement on its
register and adjoins the full matrix algebra of that register to its
local algebra. Keep any extra selectors as independent classical
averages. For a valid record prefix \(c\), the local coarse projection
\(Q_{p,c}\) is defined because the exposed questions are fixed. With
\(\xi\) the vector including registers, set
\[
    v_c=W_t^{1/2}\Bigl(\prod_p Q_{p,c}\Bigr)\xi,\qquad
    r_c=\norm{v_c}^2,\qquad R' = R_j = \E\sum_c r_c .
\]
Diagonal controls and orthogonality recover the original probabilities
and side pairings. Omit \(Q_{p,c}\) from this formula for squared norm
and call the result \(D_c^p\). Then
\begin{equation}\label{eq:charge}
                  r_c\le D_c^p,\qquad \sum_c D_c^p\le1 .
\end{equation}
After deletion of port \(p\), different valid prefixes still differ
by recoverability. The remaining joint projections are orthogonal,
and the side weights commute with them and are bounded by \(I\).
This is why a parity check suffices even without pairwise agreement.

For port \(p\) and candidate next block \(i\), fix its entire local list
at \(i\) to a basis label \(x\) in \(v_c\), stripping the square root
of the label probability. Write this vector as \(v^p_{c,x}\). For the
enlarged local algebra \(\widetilde M_p\) let
\[
  L_{p,i,c}=\E_x\norm{(\omega_{v^p_{c,x}}-\omega_{v_c})
                                |_{\widetilde M_p'}} .
\]
Apply Lemma~\ref{lem:restrict} to this port's whole remaining list
string. With \(Q_{p,c}\) omitted, the restricted functional is independent
of the string and has mass \(D_c^p\). Indeed the full commutant acts
trivially on the private register, and other projections and side weights
are independent of these labels. Restoring \(Q_{p,c}\) decreases each
positive commutant pairing. Orthogonality makes superposition and mixing
identical on this commutant. Thus
\(\sum_i L_{p,i,c}^2\le24r_c^2\ln(D_c^p/r_c)\), omitting zero terms.

There are \(M=N-|B|-j\ge\theta N/2\) candidates. Cauchy--Schwarz over
\(i\), then over \(c\) and the exposed data, gives
\begin{equation}\label{eq:average}
        \E\sum_c L_{p,i,c}\le R'\sqrt{24\ln(1/R')/M}.
\end{equation}
Here Jensen with weights proportional to \(r_c\) and
\eqref{eq:charge} yields
\(\E\sum_c r_c\ln(D_c^p/r_c)\le R'\ln(1/R')\).
There is no factor counting the prefixes.

Use Lemma~\ref{lem:change} for each port to approximate its singly
fixed vector by \(U_{p,x}v_c\), with separate private dilation registers.
For a whole tuple \(x\) write \(v^{\mathrm{all}}_{c,x}\) for the simultaneously
fixed vector and \(u_{c,x}=(\prod_p U_{p,x_p})v_c\). We have
\begin{equation}\label{eq:reconstruct}
 D^2:=\E\sum_c\norm{u_{c,x}-v^{\mathrm{all}}_{c,x}}^2
      \le 2r^2 R'\sqrt{24\ln(1/R')/M}.
\end{equation}
Telescope the moves, comparing each on a vector with the earlier labels
exactly fixed. The mean squared error equals that for the singly fixed
move since the move acts trivially on earlier registers and their basis
components are orthogonal. Later unitaries preserve the error norm.
Bound the squared norm of the sum by \(r\) times the sum of squared
norms and use \eqref{eq:move} and \eqref{eq:average}. Both arrays in
\eqref{eq:reconstruct} have mean total squared norm \(R'\).

For fixed exposed data, \(c,i\), the \(u_{c,x}\) experiment is a legal
one-block strategy. Each move depends only on the local new input.
Use fixed-length answer codes for the controlled measurements and a
total local decoder for the actual question, with a legal default on
unused codes. This covers internal register labels that differ from
the actual input. When labels agree it preserves the word statistics.
The \(v^{\mathrm{all}}_{c,x}\) experiment gives the true transitions because
both prefix and next answer are coarse grainings of the original word
measurement.

\subsection{Potential estimate and smoothing}\label{sec:smoothing}
\begin{proof}[Completion of the proof of Theorem~\ref{thm:smooth}]
At an early step subtract the parent potential on all branches and add
the child potential only on successful branches. With the \(W_t^{1/2}\)
filter included, the unfiltered change pairs with \(aY_z\). A failure
also subtracts the pairing with
\(W_t^{-1/2}P_{t,z}W_t^{-1/2}\ge I/2\), by \eqref{eq:comparison} and
\(P\ge W\). The congruence does not require parent and child side tests
to commute. Thus an upper bound pairs the true fixed-input vectors with
\(aY_z-\id_{\{\mathrm{failure}\}} I/2\). The controlled tests are
contractions by outcome orthogonality, side commutation and
\(a(C+1)\le1/8\). Replacing the true vectors by \(u_{c,x}\) costs at
most \(2\sqrt{R'}D\) by Cauchy--Schwarz. Apply \eqref{eq:penalty} and
\eqref{eq:reconstruct} to obtain
\begin{equation}\label{eq:drift}
 \Phi_{j+1}-\Phi_j
 \le R'\left[-\kappa+2\sqrt{2}\,r
             \left(\frac{24\ln(1/R')}{M}\right)^{1/4}\right].
\end{equation}
The change is zero if \(R'=0\). Set
\[
       \nu=\min\left\{ad/4,\ \frac{\theta}{48}
                    \left(\frac{\kappa}{8r}\right)^4\right\}.
\]
For \(R'\ge\exp(-\nu N)\) the bracket is nonpositive. For smaller
\(R'\) use the original increment bound \(a(C+1)R'\le\exp(-\nu N)\).
Hence \(\Phi_L\le\Phi_0+N\exp(-\nu N)\). Thereafter the full \(C\)-bit
drop gives \(H_{t,z}\le H_t\). The potential cannot increase and lost
branches have nonnegative mass. This also covers the exempt positions.

Suppose the initial tests satisfy
\begin{equation}\label{eq:tests}
       2^{-CN}\sum_{u,w}\sigma(F_{u,w})\le 2^{-(b-R+4d)N}.
\end{equation}
At the root \(P(H)\le H^a\), so scalar Jensen bounds \(\Phi_0\) by
\[
       \left[2^{(b-R+3d)N}
             \bigl(2^{-(b-R+4d)N}+\zeta\bigr)\right]^a .
\]
At a leaf the exponent is
\[
 \gamma_N=(-h-R+3d)N+(h+R-d)L
     \ge [2d-(h+R-d)\theta]N\ge dN .
\]
The averaging retained the true label with probability at least
\(2^{-N}\). Since \(d\ge1\), we have \(H_{\mathrm{leaf}}\ge F_{u,w}\)
and \(P_{\mathrm{leaf}}\ge F_{u,w}/2\) by monotonicity and the scalar
inequality on effects. The leaf tests are independent of the order.
Let \(\zeta\) decrease to zero. On exact survival off \(B\) the total
tested mass is at most
\[
    2\bigl(2^{-adN}+N\exp(-\nu N)\bigr)\le 2(N+1)\exp(-\nu N).
\]
Choose \(0<\eta\le\theta/2\) such that
\(-\eta\ln\eta-(1-\eta)\ln(1-\eta)\le\nu/2\).
Each passing fault set lies in a \(B\) of size \(\floor{\eta N}\).
The binomial bound gives at most \(\exp(\nu N/2)\) such sets.
Summing positive tests and using total mass at most one gives
\(\sum_{u,w}\rho_{u,w}(F_{u,w})\le\Delta_N\) whenever
\eqref{eq:tests} holds. This also bounds every subevent.

\paragraph{From positive tests to a normal array.}
Write \(D_0=2^{-hN-H_0}\sigma\). For each label take a norm-attaining
positive decomposition \(\rho_{u,w}-D_0=f_+-f_-\) as in
Lemma~\ref{lem:change}. The sum of positive masses is the supremum of
the total differences on families of effects, since an effect is half
the identity plus half a self-adjoint contraction. A positive total
difference implies \(\sum_{u,w}D_0(F_{u,w})\le1\). This gives
\eqref{eq:tests} by \(C-h=b\). Hence the positive masses sum to at most
\(\Delta_N\).

For each label use the cyclic representation of
\(\Gamma=D_0+f_+=\rho_{u,w}+f_-\) with vector \(\xi\). Let \(A,Q\)
be the positive commutant contractions representing \(\rho_{u,w},D_0\).
Replace \(A^{1/2}\xi\) by \(A^{1/2}Q^{1/2}\xi\) and denote its
functional by \(\tau_{u,w}\). Since \(A\le I\) commutes with the side
algebra, \(\tau_{u,w}\le D_0\), which also gives normality. The squared
vector change is at most
\[
       \norm{(I-Q^{1/2})\xi}^2
             \le \Gamma(I)-D_0(I)=f_+(I).
\]
The direct sums of old and new vectors have norms bounded by \(1\)
and \(1+\sqrt{\Delta_N}\le2\). Expanding their pairings and applying
Cauchy--Schwarz gives \eqref{eq:dom}.
\end{proof}

\section{Hashing against a von Neumann algebra}\label{sec:hash}

\begin{lemma}[Public hashing]\label{lem:hash}
Let \(f_w\) be positive normal functionals on a side von Neumann
algebra, \(f=\sum_w f_w\), \(P=f(I)\), and \(f_w\le\Lambda\sigma_0\)
for a state \(\sigma_0\). Suppose a fresh independent public hash into
\(K\) bins has collision probabilities at most \(1/K+\alpha\) for
distinct words, where \(\alpha\ge0\). Keeping the public choice, the
distance from uniform bins times the actual marginal is at most
\begin{equation}\label{eq:hash}
                   \tfrac12\sqrt{KP(\Lambda+\alpha P)} .
\end{equation}
Classical side registers are allowed by direct sums.
\end{lemma}

\begin{proof}
Assume \(P>0\) and compress to the support of \(f\). Positivity and
Cauchy--Schwarz imply all \(f_w\) factor through this compression.
The compressed reference has mass at most one. In the faithful normal
cyclic representation of the compressed \(f\), the vector \(\Omega\)
is separating with \(\norm{\Omega}^2=P\). Use the dominated form of
Lemma~\ref{lem:change} to write
\(f_w(x)=\ip{\Omega}{xH_w\Omega}\) with positive commutant contractions
summing to \(I\). By Tomita's commutation theorem~\cite{Takesaki},
the closure of \(x\Omega\mapsto x^*\Omega\) has polar form
\(J\Delta^{1/2}\), with \(J\) an antiunitary involution fixing \(\Omega\)
and interchanging the algebra and its commutant.

The \(B_w=JH_wJ\) are a POVM in the side algebra. Write \(B_c,H_c\)
for the sums with real coefficients \(c_w\). For any self-adjoint
contraction \(x\),
\[
       \sum_w c_w f_w(x)
        =\ip{\Delta^{1/4}x\Omega}{\Delta^{1/4}B_c\Omega}.
\]
Indeed \(\Delta^{1/2}y\Omega=Jy\Omega\) for self-adjoint \(y\),
so \(\Delta^{1/2}B_c\Omega=H_c\Omega\) and the vectors belong to the
stated domains. The first quarter-power vector has squared norm at
most \(P\) by Cauchy--Schwarz and antiunitarity. The second has squared
norm \(\ip{B_c\Omega}{H_c\Omega}\). Consequently
\[
        \Bigl\|\sum_w c_w f_w\Bigr\|^2
         \le P\sum_{w,v}c_wc_v f_w(B_v).
\]
The coefficients \(f_w(B_v)\) are nonnegative, have total \(P\) and
diagonal sum at most \(\Lambda\) by domination. For hash \(H\) take
\(c_w=\id_{\{H(w)=j\}}-1/K\), sum over bins \(j\) and average over
\(H\). The averaged cross coefficient is the collision probability
minus \(1/K\), and the diagonal coefficient is at most one.
Cauchy--Schwarz over bins and choices gives \eqref{eq:hash}.
\end{proof}

In \eqref{eq:dom} adjoin \(u\) to the side. The comparison array has
\(\Lambda=2^{-H_0}\) relative to the uniform input times \(\sigma\).
Disclosing a deterministic message of at most \(l\) bits computed from
the raw word and public data multiplies \(\Lambda\) by at most \(2^l\)
when the message is encoded into \(l\) bits with publicly determined
length. Use the padded uniform reference. Apply the same map to both
arrays. Independent public choices preserve the bound. Passing back
to the real and ideal arrays costs at most \(3\sqrt{\Delta_N}\) in
total by contractivity. All applications below use \(P\le4\) on the
comparison. No trace on the side algebra has been assumed.

\section{Conference key from the GHZ ports}\label{sec:conference}

Use all \(r\) record strings, with zero records on odd cells. Put
\(g=r-1\ge2\), \(R=gm/2\), \(b=rm\) and \(d=m/(128g)\). Fix a
sufficiently large prime \(k\) so \(d\ge1\) and \(h=rk\le d\).
Theorem~\ref{thm:smooth} gives
\[
              H_0=T\left(\frac g2-\frac1{32g}\right),
                   \qquad T=mN .
\]
Write \(h_2\) for binary entropy in bits with zero terms omitted. Choose
\(0<\xi<1/2\) so \(\xi m\le\eta\) and \(h_2(\xi)\le1/(128rg)\).
After disclosing inputs count the even cells \(s\). Abort unless
\(\lvert s-T/2\rvert\le T/(32g^2)\). In a fixed public order each
user obtains a length-\(s\) string from these positions.

\begin{enumerate}
\item Set \(v=\ceil{T/(64rg)}\) and \(l=\ceil{(g-1)s/g}+v\).
After collection each user sends the syndrome of its string under
its own independent uniform public \(l\times s\) binary matrix. Each
user seeks a unique tuple of the other \(g\) strings meeting their
syndromes and making at most \(\floor{\xi T}\) parity errors together
with its own string.
\item Each user sends a tag of its own string using an independent
fresh public \(v\times s\) binary matrix. All decoding precedes the
tag choices. Each user announces success exactly when it found a
unique candidate and all candidate strings match their tags. Use a
fixed message schedule even on local failure. Require unanimous success.
\item Each user assembles all \(r\) strings in the same order, inserting
zeros into ignored positions. Hash the full candidate with one fresh
common uniform binary matrix to \(\ell=\floor{T/(4g)}\) bits.
\end{enumerate}

\paragraph{Joint error.}
A uniform \(l\)-row binary matrix maps any nonzero difference to zero
with probability \(2^{-l}\) by independence and fairness of the row
dot products. Given all data before verification, an accepted wrong
reconstruction has mass at most \(rg\,2^{-v}\) by a union bound.
On correct acceptance at most \(\floor{\xi T}\) parities are wrong,
so at most \(\floor{\eta N}\) blocks fail.

All syndromes and tags are deterministic functions of the full raw
tuple and public matrices, even on imperfect parities. The flags are
fixed on correct acceptance. Include the independent matrices with
their original weights as justified in Section~\ref{sec:public}.
With \(l_{\max}\) the largest allowed syndrome length, use
\eqref{eq:hash} with \(K=2^\ell,\ \alpha=0\) and a uniform padded
reference, so \(\Lambda\le 2^{-H_0+r(l_{\max}+v)}\). The leakage satisfies
\[
 \begin{aligned}
 r(l_{\max}+v)
 &\le (g-1/g)\bigl(T/2+T/(32g^2)\bigr)+2rv+r\\
 &\le T\left(g/2-7/(16g)\right)+3r .
 \end{aligned}
\]
Hence \(\ell+\log\Lambda\le-5T/(32g)+3r\).
Comparing wrong acceptance to its own ideal marginal costs at most
its mass. The joint key error is at most
\[
           rg\,2^{-v}+3\sqrt{\Delta_N}+\sqrt{2^\ell\Lambda},
\]
exponentially small in \(T\) for fixed \(r,k\).

\paragraph{Honest acceptance.}
Suppose the count and parity budgets hold. For a fixed user consider
a competitor changing a particular set of \(j\) other strings.
Specify \(j-1\) of them arbitrarily and a candidate parity-error
pattern. These determine the last changed string. There are at most
\(2^{(j-1)s+Th_2(\xi)}\) such candidates. Indeed the binary ball of
radius \(\floor{\xi T}\) in \(T\) positions has size at most
\(2^{Th_2(\xi)}\), since each of its words has probability at least
\(2^{-Th_2(\xi)}\) under independent Bernoulli-\(\xi\) errors.
Independent syndrome collisions cost \(2^{-jl}\), and
\[
                     jl-(j-1)s\ge jv \qquad (1\le j\le g).
\]
Since \(Th_2(\xi)\le v/2\), the extra abort probability is bounded
by \(r2^g2^{-v/2}\) over all users and changed sets.

The even count is a sum of \(N\) independent block counts in \([0,m]\)
with mean \(m/2\) each. Hoeffding's inequality~\cite{Hoeffding} bounds
failure of the count test by \(2\exp(-2N/(32g^2)^2)\).
Add the probability of exceeding the parity budget, zero for ideal
play. With independent cell faults of probabilities at most \(\xi/2\),
the moment of two to the fault count is at most \(\exp(\xi T/2)\),
giving exponentially small excess probability. The basic rate is
\(1/[4(r-1)]\) per submitted cell. Every user reconstructs the common
tuple without a helper disclosing a raw string.

\section{Public refinements and two-party keys}\label{sec:public}

\subsection*{Keeping public randomness through acceptance}
Append a finite independent public choice \(c\) of law \(\pi\) after
collection and before the final hash. One can draw maximal matrices
and take the needed rows and columns as functions of \(u\).
On a good subevent of the fault budget, possibly depending on \(c\)
and all answers, the refined array satisfies
\(\rho_{u,w,c}\le\pi(c)\rho_{u,w}\) for the original allowed-fault
array. Given effects \(F_{u,w,c}\), set
\(F_{u,w}=\sum_c\pi(c)F_{u,w,c}\). If the total difference against
\(\pi(c)D_0\) is positive, \(F_{u,w}\) satisfies \eqref{eq:tests}, and
the tested refined mass is at most \(\Delta_N\).
The positive-part and vector argument of Section~\ref{sec:smoothing}
gives the same mass and distance bounds with order bound \(\pi(c)D_0\).
On impossible labels we may set the comparison to zero. This handles
correct acceptance and input count restrictions with their actual
probabilities. The good event must be independent of the fresh final
hash conditional on the data preceding that hash.

\subsection*{A two-port key}
Use equal binary records with \(b=m,\ R=\rho m\), where \(\rho=1\)
for the square and \(\rho=\dcl/2\) for a classically inconsistent BCS
with perfect commuting play. Choose \(d=R/16\) and \(k\) large enough
that \(d\ge1,\ h\le d\). Thus \(H_0=3RN/4\).
Fix \(0<\xi<1/2\) with \(\xi m\le\eta\) and
\(h_2(\xi)\le\rho/16\). Use
\[
        v=\ceil{RN/16},\qquad
        l=\ceil{Th_2(\xi)}+v,\qquad \ell=\floor{RN/4}.
\]
Disclose both input words. Alice sends her syndrome under an independent
uniform public \(l\)-row binary matrix. Bob seeks a unique syndrome
match within Hamming distance \(\floor{\xi T}\) of his word. Alice then
sends a tag under a fresh independent public \(v\)-row matrix. Bob
reports pass only on successful decoding and tag agreement. On pass
use a fresh common uniform matrix to hash the two candidates to
\(\ell\) bits.

Correct acceptance implies the fault budget, since one mismatch is
one cell failure. Verification, public refinement and \eqref{eq:hash}
bound the joint error by
\[
           2^{-v}+3\sqrt{\Delta_N}+2^{(\ell+l+v-H_0)/2}.
\]
Here \(\ell+l+v-H_0\le-5RN/16+3\). The honest abort probability is
at most \(2^{-v}\) plus the probability of exceeding the distance budget,
by the binary ball bound and syndrome collisions. For any finite common
record alphabet use the injective encoding from
Proposition~\ref{prop:gap}. Each unequal cell changes at least one bit.
Replace \(Th_2(\xi)\) in the syndrome length by
\(bN h_2(\xi T/(bN))\) and choose \(\xi\) small enough that this
quantity is at most \(RN/16\). A positive encoded radius is possible
at every fixed alphabet size.

\subsection*{A conference over isolated links}
For a fixed number of users run two-party links on a star in parallel,
with a distinct isolated center port for each link. Require commutation
of the port algebras of distinct links and use independent coins. For
one link include the entire algebras of all other links and \(\cE\)
in its side algebra. The remaining measurements and discussion are
channels on that side. Replacing a link key by identical uniform copies
retains the actual public marginal and pass flag. These replacements
on separate key labels commute, so a hybrid argument bounds the error
by the sum of the link errors. Abort if any link aborts. Otherwise
truncate to the common length and publish the XOR of the first center
key with each other center key. For independent ideal keys the masks
are independent of the first key and every user recovers it. This
construction requires multiple center ports. Section~\ref{sec:conference}
uses one port per user.

\section{Net randomness expansion with all coins counted}\label{sec:expansion}

In the single-controller model choose a fixed large prime \(k\) so
\(d=R/16\ge1\) and \(h\le d\). For GHZ keep the first \(g=r-1\)
record bits per cell. For the square and BCS keep Alice's bit. Use
the matched records or port selector of Proposition~\ref{prop:gap}
for the other games. Retain the entire \(n=bN\) bit word on at most
\(\floor{\eta N}\) faulty blocks. After collection disclose all input
coins including the selector and redundant bits, and the pass flag.
No answers are public. We first give a construction with
\(\ell=\floor{RN/2}\) output bits.

\paragraph{A one-bit hash.}
Set
\[
   \epsilon=2^{-\floor{N^{1/3}}},\qquad
   f=\ceil{\log(16n^3/\epsilon^2)},\qquad D=2f .
\]
In \(\F_{2^f}\) interpret the raw bits as coefficients of a polynomial
\(P_w\) of degree less than \(n\). Draw independent uniform field
elements \(u',v'\) with \(D\) bits. Return \(L(v'P_w(u'))\) for a
fixed nonzero binary linear functional \(L\). The field is obtained as
the distinct roots of \(X^{2^f}-X\) in a splitting field, closed under
field operations by repeated squaring. A difference polynomial of
distinct words has at most \(n-1\) roots. Off its roots the output
difference is fair by multiplication with \(v'\). Thus the collision
probability is at most \(1/2+\alpha\), with
\[
                  \alpha\le n2^{-f}\le\epsilon^2/(16n^2).
\]

\paragraph{Reusing public bits.}
Following the weak-design approach to extraction~\cite{Trevisan,RRV,DPVR12},
choose \(\ell\) ordered subsets \(S_j\) of a \(D\times4D\) array
of public random bits, each with one position in each row. Require
\[
               \sum_{i<j}2^{|S_i\cap S_j|}\le4(j-1)/3.
\]
A uniform such set has mean contribution
\((1+1/(4D))^D\le4/3\) against any earlier set, by comparison of
the binomial terms with a geometric series. Choose the first acceptable
set in a fixed enumeration or minimize conditional expectations row
by row. This choice is deterministic. Apply the one-bit hash using
the positions of each \(S_j\) in row order.

\paragraph{Error and cost.}
In the comparison array of \eqref{eq:dom} replace outputs by independent
fair bits from last to first. At step \(j\) fix the public array outside
\(S_j\). For each earlier bit disclose to the side its truth table as
the overlapping coordinates vary. The tables depend only on the raw
word and the fixed outside bits. They occupy at most
\(\floor{4(\ell-1)/3}\) bits and, with the current public randomness,
determine all earlier outputs. The \(D\) current bits remain independent.
The order constant in Lemma~\ref{lem:hash} after the tables is bounded by
\[
       2^{-3RN/4+4(\ell-1)/3}
           \le 2^{-RN/12}\le\epsilon^2/(16n^2)
\]
for all sufficiently large \(N\). At \(K=2\) and \(P\le4\),
\eqref{eq:hash} costs at most \(\epsilon/n\). Restore earlier outputs
from the tables, discard the tables and keep all public bits.
These operations contract the error. Since \(\ell\le n\), summing
the hybrids costs at most \(\epsilon\). Converting both real and ideal
comparisons back costs \(3\sqrt{\Delta_N}\) only once. Thus
\[
 \begin{aligned}
       \text{bits spent}&=hN+4D^2,&
       \text{bits output}&=\floor{RN/2},\\
       \text{error}&\le3\sqrt{\Delta_N}+\epsilon,&
       \liminf_{N\to\infty}\frac{\ell-hN-4D^2}{T}
           &\ge\frac{7R}{16m}>0 .
 \end{aligned}
\]
The additional cost is \(O(N^{2/3}+\log^2 N)\).
Ideal play passes surely. For independent cell failures of probability
at most \(\eta/(2m)\), if \(F\) counts failed cells, then
\(\E 2^F\le\exp(\eta N/2)\). More than \(\floor{\eta N}\) failed
blocks implies \(F>\eta N\), which has exponentially small probability.

\paragraph{A noiseless sequence.}
With acceptance restricted to zero faults, take admissible fixed grid
sizes tending to infinity. At each size take \(N\) large enough for
extraction, for error below \(1/k\), and for extra randomness at most
\(T/k\). Then \(h/m\) tends to zero while \(R/m\) stays fixed. This
gives sublinear total input along a diagonal sequence. Its fault
tolerance need not be uniform in \(k\).

\section{Achievable rates}\label{sec:rates}

We now vary fixed parameters to prove all rates in
Theorem~\ref{thm:scope}. Each positive slack fixes one protocol.
The allowed cell-noise interval may shrink as the slack tends to zero.

\paragraph{Independent questions for keys.}
Theorem~\ref{thm:smooth} requires only finite \(h\) at fixed block size.
The ratio \(d/C\) sets the fraction of the order reserved for later
steps, and \(H_0\) has no subtraction of \(h\). For key agreement one
may therefore use \(m\) separate independent labels per port per block,
with \(h\) linear in \(m\). The separation and perfect-play proofs still
apply, as do the mean and concentration bound for even cells.
Unsupported tuples are still ignored. The grid keeps input costs small
when these costs count toward expansion.

\paragraph{Conference key.}
For rational \(0<\lambda<1/(2g)\) take \(d=\lambda m/32\) and choose
\(m\) large enough for \(d\ge1\). Now \(H_0/T=g/2-\lambda/8\).
Use Section~\ref{sec:conference} with count tolerance \(\lambda T/(8g)\),
tag length \(v=\ceil{\lambda T/(16r)}\), \(h_2(\xi)\le\lambda/(32r)\)
and \(\xi m\le\eta\). Keep the syndrome formula and output
\(\floor{(1/(2g)-\lambda)T}\) bits. The candidate bound still has
\(Th_2(\xi)\le v/2\). The message cost satisfies
\[
 \begin{aligned}
 r(l_{\max}+v)
    &\le (g-1/g)\bigl(T/2+\lambda T/(8g)\bigr)+2rv+r\\
    &\le [g/2-1/(2g)+\lambda/4]T+3r .
 \end{aligned}
\]
Thus \(\ell+\log\Lambda\le-5\lambda T/8+3r\). The concentration
exponent is positive at fixed \(\lambda\).

\paragraph{Two-port key.}
Let \(\rho=R/m\) and \(0<\lambda<\rho\). Take \(d=\lambda m/32\ge1\)
and \(v=\ceil{\lambda T/16}\). Choose a binary ball whose log size is
at most \(\lambda T/16\) and whose encoded distance radius is at most
\(\eta N\). A positive linear radius exists since \(b/m\) is fixed.
Use \(\ceil{\lambda T/16}+v\) syndrome bits and \(v\) tag bits.
Output \(\floor{(\rho-\lambda)T}\) bits. This gives
\(\ell+l+v-H_0\le-11\lambda T/16+3\) with the same collision and
correctness estimates.

\paragraph{Expansion.}
For \(0<\lambda<\rho=R/m\), take \(d=\lambda m/32\ge1\), \(h\le d\)
by fixing a large grid. Output \(\ell=\floor{(\rho-\lambda/2)T}\)
bits. Keep the one-bit rule and \(f,D,\epsilon\) from
Section~\ref{sec:expansion}. With \(q\) outputs left, choose
\(\ceil{q/2}\) sets by the same rule in a new \(D\times4D\) array,
then repeat on the remaining outputs. Earlier arrays are disjoint.
Each output incurs truth-table cost at most
\[
          \ell-q+\tfrac43(\ceil{q/2}-1)\le\ell-1.
\]
Since \(H_0=(\rho-\lambda/8)T\), the remaining exponent of domination
is at least \(3\lambda T/8\), exceeding
\(\log(16n^2/\epsilon^2)\) for large \(T\). The additional random bits
number \(4D^2\ceil{\log(\ell+1)}=o(T)\). Subtracting all coins yields
limiting net rate at least \(\rho-17\lambda/32>\rho-\lambda\).
The earlier completeness and error bounds apply with the new fixed
parameters. Rational choices of slack suffice to approach every stated
rate.

\section{Converse bounds for the honest GHZ and square sources}\label{sec:converse}

\begin{theorem}[Honest-source key bounds]\label{thm:upper}
Fix independent honest states in each cell and the measurements of
Section~\ref{sec:games}. Disclose all question coins. Allow classical
processing of the complete answer words, independent private coins
and interactive authenticated public discussion, with no other
shared private source. At passing probability tending to one and
vanishing joint error, the limiting upper key rate is at most
\(1/[2(r-1)]\) for GHZ and one for the square.
\end{theorem}

\begin{proof}
Let \(U\) consist of the question coins and independent public
randomness, even if disclosed later. Let \(V_p\) consist of port \(p\)'s
complete answers and remaining independent private coins. For finite
variables define conditional total correlation given public data \(F\)
by
\[
       D(F)=\sum_p H(V_p\mid F)-H(V_1,\ldots,V_r\mid F),
\]
with Shannon entropies in bits. Inputs are fixed given \(U\). Each
GHZ cell has uniform marginals. On an even tuple the joint law is
uniform over its parity class. On an odd tuple the law is uniform
on all outputs, since the proper characters vanish and the full
character has mean \(\cos(\pi\wt(x)/2)=0\). The states are independent
given the inputs. Thus \(D(U)=T/2\), with independent local coins
contributing zero. This calculation uses only the cell input
marginals and independence from preparation.

For the square, a legal line with signs \(a_1,a_2,a_3\) on observables
\(L_1,L_2,L_3\) has projector
\((I+a_1L_1+a_2L_2+a_3L_3)/4\), by multiplying the first two
sign projections and using the line product. Distinct entries are
orthogonal in normalized matrix trace. A row and column have only the
intersection in common. Transferring the column measurement gives
joint probability \((1+ab)/16\) for legal assignments with intersection
signs \(a,b\). Marginal entropies are two bits each and joint entropy
is three bits. Thus \(D(U)=T\).

For a message \(M\) determined by a sender's view and public data \(F\),
the chain rule gives
\[
 D(F)-D(F,M)
   =\sum_p I(V_p\,;M\mid F)-I((V_1,\ldots,V_r)\,;M\mid F)\ge0 .
\]
Indeed the sender's term equals \(H(M\mid F)\). For a sender selected
by the transcript apply this conditionally at each value of \(F\).
Include the public pass flag. For almost surely terminating discussions,
truncate, abort on timeout and take the timeout probability to zero for
fixed \(T\). Replacing views by local outputs given the transcript also
decreases total correlation by data processing. To see this, write it
as the sum over \(p\) of the mutual information between that view and
all earlier views in a fixed ordering, conditional on the transcript.

Let \(p_0\) be pass probability, \(\varepsilon\le1/2\) the joint error
and \(\ell\) the fixed key length. Use a common abort symbol.
Discard \(\cE\), then couple the real and ideal outputs conditionally
on their common public transcript by matching common probability
masses. Average disagreement is at most \(\varepsilon\). On an
alphabet of size \(A\), conditioning also on the disagreement flag
bounds the absolute change in conditional entropy by
\(h_2(\varepsilon)+\varepsilon\log A\). Apply this to the \(r\)
individual outputs and their joint output, of alphabet size at most
\((2^\ell+1)^r\). The ideal total correlation is
\((r-1)p_0\ell\), so
\[
 (r-1)p_0\ell
    \le D(U)+(r+1)h_2(\varepsilon)+2r\varepsilon(\ell+1).
\]
Move the term proportional to \(\varepsilon\ell\) to the left and
divide by \(T\). The claimed bounds follow as \(p_0\to1\) and
\(\varepsilon\to0\).
\end{proof}

These bounds match the achievable suprema in Section~\ref{sec:rates}
for these experiments. They leave open protocols with other device
measurements, undisclosed question resources or additional quantum
operations.

\paragraph{Expansion from scored records.}
If the controller uses only scored records and public coins, honest
conditional record entropy given \(U\) is \((r-1)T/2\) for GHZ and
\(T\) for the square. The output with its abort symbol is a function
of the records and coins. Conditioning also on the public flag cannot
increase average conditional entropy. Applying the same coupling
bound to one output gives \(p_0\ell\) at most the record entropy plus
\(h_2(\varepsilon)+\varepsilon(\ell+1)\). The limiting gross and net
rates are bounded by the respective record entropies per cell. This
conclusion is restricted to the stated records and does not cover use
of additional unscored answers.

\section{Related work and verification scope}\label{sec:related}

\paragraph{Parallel and sequential security.}
Peng and Wu~\cite{PWpublic} study parallel magic-square key distribution
with disclosed questions and expansion on grids in the commuting-operator
model. Their Part~II~\cite{PWII} treats full-range CHSH expansion and
Gaussian dispersion. Its two archived versions are listed together.
Their sequential work~\cite{PWseq} treats a different time structure.
Here the question lists form a single input at each port. We derive
the local change of vector, the bound on surviving prefixes and the
public randomness cost within the paper. Recoverability permits a
missing port to be reconstructed from several records collectively.
The central averages handle nonunique traces, and the potential includes
all public question coins. The promised-input GHZ argument is separate
from the security proof.

Marwah and Dupuis (MD)~\cite{MD} study parallel device-independent key
distribution based on CHSH. Ko{\ss}mann et al.~\cite{Kossmann} study
key distribution in the commuting-operator framework. Arqand, Kundu
and Tan (AKT)~\cite{AKT} develop a compiler using flexible rigidity for
sequential protocols. The distinction between sequential inputs and
a single word matters in Section~\ref{sec:prefix}, where the analytic
order is chosen after the entire measurement is specified.

\paragraph{Rigidity.}
Coudron and Natarajan~\cite{CN} prove rigidity for parallel magic
squares. Adamson and Wallden~\cite{AW} use magic rectangles for
parallel self-testing of Bell states. Essayag and
Zabokritskiy~\cite{EZ} analyze the value and rigidity of the
\(2\times3\) magic rectangle. Fu et al.~\cite{Fu} study optimal
values and rigidity with noisy entangled resources. Our fixed-size
estimates concern the specified commuting word experiments. We use
no estimate uniform in the number of copies for extraction of an
entire noisy state.

\paragraph{Conference key agreement.}
Horodecki, Winczewski and Das~\cite{HWD} develop upper bounds for
device-independent conference key agreement. Grasselli et al.~\cite{Grasselli}
study tripartite nonlocality for conference keys and expansion.
Ishihara et al.~\cite{Ishihara} study asymmetric parity-CHSH
inequalities, and Ishihara and Takeoka~\cite{IT} study two-body
correlators with balanced Dicke states. Our GHZ protocol uses
simultaneous parity reconstruction. The converse in
Section~\ref{sec:converse} allows arbitrary classical discussion of
the specified complete honest data.

\paragraph{Dependencies and checks.}
The proofs use ordinary Hilbert space and von Neumann algebra theory,
including the Tomita theorem in Section~\ref{sec:hash}, and the
classical results cited above. They assume neither a spatial model for
soundness nor a tracial approximation or embedding hypothesis.
The companion \texttt{verify.py} checks finite Pauli, parity, incidence
and orbit identities, deterministic gaps, grid separation, central
mixtures, prefix and scalar estimates, rational matrix examples,
reconciliation counts, parameter inequalities, hash designs, matching
recodings and honest-source support counts. Run
\texttt{python3 -I -B verify.py} with Python 3.8 or later.
These checks neither optimize over arbitrary commuting strategies nor
compute \(\varepsilon_0\). They do not certify a numerical noise
threshold. Compactness, the operator estimates and the security
quantifiers rely on the proofs above.

\appendix
\section{Explicit counterexamples for arbitrary finite games}\label{sec:limits}

\subsection{Perfect score without private randomness}\label{sec:deterministic}

The single equation \(x=+1\) has one legal assignment. Bob always
returns \(+1\). Every cell wins on every word with constant raw
answers. Repeated equations or unused questions do not change the
example. Singleton question and answer alphabets give the same
obstruction.

For a game with both deterministic and entangled optima, keep the
three rows and first two column equations of the square and replace
its last column by
\[
                       x_{13}x_{23}x_{33}t=+1 .
\]
The all-positive assignment wins perfectly. So does the Pauli square
with \(t=-I\). The deterministic strategy retains the perfect score
under parallel repetition, so loss cannot distinguish these optima.

With deterministic boxes and all controller coins public, each passing
transcript fixes the output. Its distance from a uniform \(\ell\)-bit
string given the transcript is \(1-2^{-\ell}\). With \(s\) private
fair bits, including all additional private controller coins, the
output support at any public transcript has size at most \(2^s\).
For \(\ell>s\) and pass probability \(p\), testing this support gives
subnormalized distance at least
\[
                           p(1-2^{s-\ell}).
\]
No score-only guarantee of net expansion is possible in this example.

\subsection{An independent cut prevents agreement}\label{sec:cut}

\begin{proposition}\label{prop:cut}
Suppose the initial private views of two groups are independent
conditional on initial public randomness. For interactive public
discussion, pass probability \(p\), fixed key length \(\ell\) and
joint error \(\varepsilon\),
\[
                        2\varepsilon\ge p(1-2^{-\ell}).
\]
\end{proposition}
\begin{proof}
Include all fresh private coins in the initial views. Fix a public
transcript including disclosed coins and flags. Its compatibility set
is a rectangle. Inductively each next sender's action restricts only
its own view given the fixed earlier messages. This also covers variable
stopping times. Thus the two views remain independent conditional on
the transcript.

Take one key from each side and let \(a\) be the mass of passing
agreement of these keys. At each passing transcript their conditional
agreement is the dot product of the two distributions, bounded by the
largest point probability of the first. The best public guess of the
first key therefore succeeds on pass with mass at least \(a\).
Disagreement and guessing tests against the joint ideal state give
\(p-a\le\varepsilon\) and \(a\le p2^{-\ell}+\varepsilon\).
Combining them proves the bound.
\end{proof}

The deterministic optimum above has this cut structure. Always
aborting gives no key. Even a strict classical gap can coexist with
an independent participant. Start with the two-port square, add a sign
\(f\) to Alice's answer and give a third player an independent bit
\(z\). Require both square success and third answer \((-1)^z f\).
All three answers enter the predicate, and the square enforces a
strict gap. A perfect realization uses the square strategy, \(f=+1\)
and third answer \((-1)^z\). The third player's view can be independent
of the others. Parallel play preserves this cut, so
Proposition~\ref{prop:cut} precludes a conference key with high
acceptance and vanishing error. One may constrain further independent
ports in the same manner.

\subsection{A connected inconsistent BCS with two perfect representations}

Take the six square equations on the nine \(x_{ij}\), with row signs
\(+1\) and column signs \(+1,+1,-1\). Add \(u,v,w\) and the equations
\[
             x_{11}uv=+1,\qquad x_{12}uw=+1,\qquad x_{13}vw=+1 .
\]
Every variable occurs at least twice, and the incidence graph is
connected. Multiplying the original six equations still gives a square
on the left and \(-1\) on the right, excluding any scalar assignment.

Use the Pauli square and either scalar \(u=+I\) or \(u=-I\).
Set \(v=ux_{11}\) and \(w=ux_{12}\). The first row commutes and
\(x_{13}=x_{11}x_{12}\), so the new equations hold with commuting
entries. The trace construction gives two perfect strategies. On the
same question \(u\) the expectations are \(+1\) and \(-1\). Any
isometry intertwining the labeled observables on the state preserves
this expectation. Thus there is no unique rigid ideal even at one copy.
Correlate the choice across cells and record it in a central side
register. The \(u\) outcomes then carry no private entropy, and an
independent product law for all measured data can fail.
Proposition~\ref{prop:gap} still guarantees entropy somewhere in the
record within each central box.

\paragraph{Realization in Type-III algebras.}
Scalar effects act in any allowed algebra. For a finite entangled
realization let each port act on its finite register and adjoin a
passive Type-III factor with a normal product state on the added
systems. Matrix amplification preserves type III. The side can also
include a passive Type-III factor. Thus the counterexamples already
occur with Type-III ambient local factors. Spatial realizations suffice
to disprove a universal commuting-model assertion.

\subsection{The roles of the question law, noise and input cost}

\paragraph{Promises.}
For \(t\ge2\) have every GHZ player XOR its second input bit into its
first output bit. The first total parity changes by the XOR of all
second inputs, zero under the promise. In the honest strategy the first
sign actions on a unit vector are then negatives for two words with
the same first bit and opposite second bits. One input-independent
isometry cannot identify both with the same first-coordinate observable.
Theorem~\ref{thm:promise} still gives the state and private distribution.
The independent-input protocol detects the change on an even first
column with an odd second column.

\paragraph{Mean loss.}
In a \(t\)-fold square replace one coordinate by a deterministic legal
line strategy and play honestly elsewhere. The mean loss is at most
\(1/t\), yet a specified intersection sign there is certain given its
questions. Its distance from the ideal fair bit is \(1/2\). No
whole-word measurement estimate tending to zero with mean loss can
hold uniformly in \(t\) for this test.

\paragraph{Faults and public randomness.}
A sufficient per-cell fault budget is \(\eta/m\) for fixed \(k\).
The noiseless sequence of Section~\ref{sec:expansion} makes no claim
of a \(k\)-independent tolerance. If an \(s\)-bit uniform public
randomness string admits even one accepting transcript, fix the local
returns for its particular questions and extend them to deterministic
tables. With all randomness public this gives a contribution of at
least \(2^{-s}(1-2^{-\ell})\) to worst-case error. In general one
cannot combine sublinear public randomness, nonempty acceptance and
error exponentially small in the total cell count.

\paragraph{Playability and scope.}
Opposite equations \(x=+1\) and \(x=-1\) are inconsistent and admit no
perfect commuting solution, since the same reflection cannot satisfy
both. Perfect play is a substantive assumption. The results do not
establish security at a general subunit optimum, for arbitrary
nonrecoverable relations or under an unchanged correlated question
sampler. They neither derive a finite-dimensional realization from
a commuting one nor constrain unused parts of the apparatus. An
independent extra test, more output statistics or another trusted
resource can change the hypotheses of the obstructions.

\section*{AI Disclosure}
Qian Peng and Peiwei Wu conceived the research program, formulated the theoretical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI tools (Antigravity and Codex) assisted with proof exploration, verification scripting, and manuscript preparation.

\end{document}